\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[top=0.96in,bottom=0.93in,left=1.04in,right=1.04in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,booktabs}
\definecolor{ink}{HTML}{102E50}\definecolor{accent}{HTML}{175379}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,pdfauthor={Nicholas Beauchamp},pdftitle={A polynomial saving in adaptive evaluation of read-once formulas}]{hyperref}
\makeatletter
\def\ps@research{\def\@oddhead{\sffamily\footnotesize\color{ink}\textbf{NICHOLAS BEAUCHAMP}\quad / \quad ADAPTIVE TESTING\hfill PREPRINT V1\quad 31 DEC 2026}%
\def\@oddfoot{\sffamily\footnotesize\color{ink}Adaptive evaluation of read-once formulas\hfill \thepage}%
\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2ex plus -.4ex minus -.2ex}{.6ex}{\normalfont\large\bfseries\color{ink}}}
\makeatother
\newcommand{\E}{\mathbb E}

\newcommand{\pp}[1]{\par\textbf{\color{ink}#1}\enspace}

\newcommand{\opt}{\mathrm{OPT}}

\newcommand{\nextpage}{\newpage}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\newcommand{\Cov}{\mathrm{Cov}}
\newcommand{\id}{\mathbf{1}}

\newcommand{\head}[1]{{\sffamily\bfseries\color{ink}\fontsize{20}{24}\selectfont #1\par}\vspace{5pt}}
\newcommand{\tagline}[1]{{\small\sffamily\color{accent}#1\par}\vspace{6pt}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\enspace #1}}
\begin{document}
\head{A polynomial saving in adaptive evaluation\\of read-once formulas}
\tagline{Nicholas Beauchamp \quad \href{https://orcid.org/0009-0003-4940-3863}{ORCID 0009-0003-4940-3863} \quad / \quad 31 December 2026}

\pp{Abstract.}
We study exact evaluation of read-once AND/OR formulas. The tests have independent outcomes and arbitrary positive prices. We give a polynomial-time adaptive algorithm with expected cost at most
\[
 \left(4 n^{1/(1+\log_2\phi)}+n^{1-\log_2\phi}\right)\opt,
 \qquad \phi=(1+\sqrt5)/2.
\]
It returns a certificate on every input at arbitrary depth. The strategy keeps credit on each test as other results arrive. It can replace the next test by an attempt to finish an entire restricted formula. We bound the cost of all such attempts by charging the one that succeeds, and the time taken to fund individual tests by replaying a single comparator on the same input. The appendix characterizes when a subtree can be replaced by a single test without increasing the optimal expected cost in any independent context.

\section{Question and result}

A read-once AND/OR tree has $n\ge1$ distinct leaves. A test at leaf $i$ costs $c_i>0$ and reveals a bit with probability $p_i\in(0,1)$ of being one. Inputs are independent. All parameters are rationals given in binary. One may move negations to the leaves and group gates into binary trees. A policy pays for the bits it reads and may interleave the subtrees freely. A valid verdict holds on every completion of the partial assignment. Let $\opt$ be the minimum expected price of such a policy.

For example, suppose any of three independent fair tests can approve a job. A contractor sells the result of the \$3 and \$9 tests together for their optimal mean price of \$7.50. The third test costs \$5. The best expected bill is \$8.75 with the bundle and \$7.75 with separate access. The difference comes from testing in the order \$3, \$5, \$9 and stopping at the first approval. Appendix~A explains when such a difference is possible.

Write $\beta=\log_2\phi$, $\alpha=1-\beta$ and $r=1/(1+\beta)=0.59023448\ldots$.

\begin{theorem}\label{t:main}
There is a deterministic exact evaluator with polynomial computation on every execution. For every exact adaptive comparison tree of random total price $T$ and largest queried price $M$, its random bill $A$ satisfies
\[
 \E A\le (2n^r+\tfrac12 n^\alpha)(\E M+\E T).
\]
In particular, $\E A\le(4n^r+n^\alpha)\opt$.
\end{theorem}

An optimal finite tree exists by backward induction. Repeated observations can be cached, and any resolved state can stop. The comparison also holds for randomized correct procedures by conditioning on their independent coins.

Happach, Hellerstein and Lidbetter \cite[Sec.~5]{hhl} recorded the question of a sublinear approximation, even at unit prices. Hellerstein, Plank and Schewior \cite[p.~3]{hps} also describe the general approximation question. Theorem~\ref{t:main} gives a power saving over a linear ratio. The stronger constant or logarithmic guarantee asked about by Hellerstein et al.\ \cite[Sec.~5]{hklw} remains open here.

\nextpage
\section{Charging an investigation that can give up}

Consider a single target verdict, oriented as a positive answer by complementing inputs and exchanging AND and OR if necessary. For now let $f$ be an increasing nonconstant function with true probability $P$. All expectations in this section use its product law. A \emph{false density} is a nonnegative decreasing function $H$ with $\E H=1$ and $H=0$ on $\{f=1\}$. Define
\[
 b_i=p_i-\E[X_i H]
     =p_i(1-p_i)\E[H(0,X_{-i})-H(1,X_{-i})],\qquad S=\sum_i b_i .
\]
Each $b_i$ is nonnegative. We use a directional form of the resampling argument of O'Donnell, Saks, Schramm and Servedio \cite[Sec.~3]{osss}.

\begin{lemma}\label{l:charge}
Let an observer query adaptively, possibly stopping without answering. It declares success only on a positive certificate of $f$. If $v_i$ is the probability of reading $i$ at least once, then
\[
                   \Pr(\text{success})\le\sum_i b_i v_i.
\]
\end{lemma}

\begin{proof}
Fix observer coins independent of both input vectors and cache all repeats. Let $Z$ indicate success. Follow the observer on $X$, keeping a separate copy of $X$ in which each coordinate just read is replaced by the same coordinate of a fresh independent vector $Y$. Given the terminal transcript, the resulting vector $W$ has the original product law. The read coordinates have been refreshed and the others remain unseen. Hence
\[
             \E Z=\E[Z(H(W)-H(X))].
\]
Telescope in query order. As $Z$ is an indicator, $Z$ times each increment is at most that increment's positive part. Just before a new query of $i$, conditional on the prefix, the other coordinates of the copy have their product law independently of $X_i,Y_i$. Only a change from one to zero can increase $H$. Its mean positive contribution is exactly $b_i$. Sum and average over the coins.
\end{proof}

\pp{Constructing the density.}
For a live subtree the ordinary candidate is $\id_{\{f=0\}}/(1-P)$. At an AND also allow either chosen child density, ignoring the other child. At an OR also allow the product of the two chosen densities. Take a candidate with least $S$, resolving ties in a fixed order. Lifting preserves the child's nonzero rates. Independence makes the rates of a product the concatenation of the child rates. The ordinary candidate is always computed from the actual event.

All candidates vanish on success. The recursion selects a normalized failure indicator of a possibly simpler formula that dominates $f$. Lemma~\ref{l:charge} permits rates zero on some relevant leaves. A complete reading succeeds with probability $P$, so $S\ge P$.

\nextpage
\section{An amplification estimate with normalization}

Set $q=1/\beta$ and $D(x)=-\ln(1-x)$. We recall the analytic ingredient and give the normalization since some residual failure probabilities will be very small.

\begin{lemma}\label{l:amplify}
The rate sum selected on a tree of $m$ leaves satisfies
\[
 S\le m^\alpha\big[(5/9)D(P)\big]^\beta ,
 \qquad P\le1/2\ \Longrightarrow\ S\le\tfrac12 m^\alpha .
\]
\end{lemma}

\begin{proof}
It suffices to prove the bounds for the ordinary candidate. Let $a_i=p_i(1-p_i)\partial_iP$, where the derivative is the difference of the true probabilities with $i$ fixed to one and zero. Then $b_i=a_i/(1-P)$. In the notation
\[
 d=\frac{2\ln 2-2+\phi^{-1}}{q},\qquad t(x)=\min(x,1-x),\qquad
 U(x)=t(x)^q\big(-\ln t(x)-d\big),
\]
the Dubiner--Zwick gate inequality \cite[Lemma~3.1]{dz} reads
\[
                  y^qU(x)+x^qU(y)\le U(xy).
\]
Symmetry gives the corresponding OR inequality. Put $L=\ln 2-d$ and $k=2^{-q}/L$.
For the constants below one may use $1.4404<q<1.4405$ and $0.003<d<0.0031$. These follow, for example, by bracketing $\sqrt5$ between $2.236067$ and $2.236068$ and summing $\ln u=2\sum_{j\ge0}z^{2j+1}/(2j+1)$, $z=(u-1)/(u+1)$, through $j=8$, with tail bounded by $2|z|^{19}/(19(1-z^2))$. In particular $L>1/2$, $qL<1$ and $k<5/9$.

For $x\le1/2$ the logarithmic derivative of $[x(1-x)]^q/U(x)$ has the sign of $1-x-qx(-\ln x-d)$. This is nonnegative since
\[
 qx(-\ln x-d)\le q(1/2-x)+qxL\le1-x.
\]
By symmetry the ratio is at most $k$. At an AND the two families of raw derivatives scale by $y,x$. The gate inequalities now give $\sum_i a_i^q\le kU(P)$ by induction.

Iterate the AND inequality on copies of $x$ until $x^j\le1/2$. Then
$jU(x)/x^q\le U(x^j)/x^{jq}=-j\ln x-d$. Taking $x=1-P$ yields $\sum_i b_i^q\le kD(P)$.

If $P\le1/2$, put $v=P/(1-P)$. Since $-\ln(2P)\le 1/(2P)-1$,
\[
 \frac{U(P)}{(1-P)^q}=v^q(-\ln P-d)
              \le vL+(1-v)/2\le L .
\]
Thus $\sum_i b_i^q\le kL=2^{-q}$. Both bounds follow by H\"older's inequality.
\end{proof}

\nextpage
\section{The joint price inequality}

Let $C$ be the least mean price of a depth-first traversal in the given binary tree. It evaluates one child fully, proceeding to the other only if needed. At each gate compare both orders. Put $W=\sum_i c_i$ and $B(m,w)=m^{1-\beta}w^\beta$. Concavity gives $\sum_j B(m_j,w_j)\le B(\sum m_j,\sum w_j)$ for positive $m_j$.

\begin{lemma}\label{l:joint}
For every live subtree the selected rates and the traversal satisfy
\[
                         S(C/P)^\beta\le B(m,W).
\]
\end{lemma}

\begin{proof}
A leaf gives $P^{1-\beta}c_i^\beta\le c_i^\beta$. At any node with $P\le3/5$ the inequality follows directly from Lemma~\ref{l:amplify} and $C\le W$, since
\[
 D(P)\le P+\frac{P^2}{2(1-P)}\le\tfrac74 P.
\]
The first step integrates $1/(1-u)\le1+u/(1-P)$ over $0\le u\le P$.

Now suppose $P>3/5$ and use child subscripts $1,2$, with probabilities $x,y$. At an AND relabel so $s=C_1/x\ge t=C_2/y$. Trying child 2 first gives $C/P\le s+t/x$. The function $(v+1/x)^\beta-v^\beta$ decreases for $v>0$. At $v=s/t\ge1$ it is at most $(8/3)^\beta-1<1$ since $x>3/5$, $\beta<7/10$ and $(8/3)^7<2^{10}$. The lift gives $S\le\min(S_1,S_2)$. Hence
\[
 S(C/P)^\beta\le S_1s^\beta+S_2t^\beta\le B(m,W)
\]
by induction and concavity.

At an OR relabel so $C_1/x\le C_2/y$. Write $x_1=x,x_2=y$ and put
\[
 t_j=\min\{W_j/C_j,1/(1-x_j)\}\ge1 .
\]
The inductive bound and Lemma~\ref{l:amplify} with $D(u)\le u/(1-u)$ give $S_j\le B(m_j,x_j t_j)$. As $P=x+(1-x)y$, direct expansion gives
\begin{align*}
 P(C_1t_1+C_2t_2)&-(C_1+(1-x)C_2)(xt_1+yt_2)\\
  &=(xC_2-yC_1)(t_2-(1-x)t_1)\ge0 .
\end{align*}
Since $C\le C_1+(1-x)C_2$, we have $C(xt_1+yt_2)\le PW$. The product candidate and concavity give $S\le S_1+S_2\le B(m,xt_1+yt_2)$, proving the claim.
\end{proof}

\nextpage
\section{One balance per test}

Use $t$ as a price threshold. It is a bookkeeping variable. Set $t=\min_i c_i$ and $z_i=0$ for every test. Retain observations and balances throughout. Stop as soon as the given observations certify either verdict in the original formula.

For each sign $s\in\{0,1\}$ orient the current residual to make $s$ positive. Substitute observed replies and then replace every remaining input priced above $t$ by zero in this orientation. Simplify the constants. Success on this restriction certifies $s$ regardless of the replaced replies. Write $P_s$ for its probability. We have $P_0+P_1\le1$ since these two certificates are incompatible. A probability of one forces termination by full support.

A sign with $P_s=0$ contributes zero rates and no traversal. Otherwise compute $C_s,b_i^s,S_s$ on the restriction, with zero rates for discarded variables. Recompute both signs at each of the following events.

\pp{1. An attempt to finish.}
If any sign satisfies
\begin{equation}\label{eq:switch}
                       C_s/P_s\le t S_s ,
\end{equation}
choose a qualifying sign by a fixed rule and run its restricted depth-first traversal without advancing $t$. Keep that order until the attempt ends or a verdict is forced. On a positive certificate stop. On an unsuccessful attempt retain every new answer, and reconsider both signs.

\pp{2. An interval of credit.}
If neither sign qualifies, put $b_i=b_i^0+b_i^1$. With the minimum of an empty set interpreted as infinity, take
\[
 d=\min\left\{\min_{j:\,c_j>t}(c_j-t),\
              \min_{i:\,b_i>0}\frac{c_i-z_i}{b_i}\right\}.
\]
Set $z_i\gets z_i+d b_i$ and $t\gets t+d$. If the second minimum was attained at $d$, pay for and reveal one such test. Break ties by index. A tied balance left full forces zero duration whenever it has positive rate, so no balance can exceed its price. A price crossing without a purchase creates a new event. No recheck of \eqref{eq:switch} is needed inside an interval.

\pp{Optional full traversal.}
For a live sign one may include a quote from the unrestricted residual, with mean price $C_*$ and completion probability one. Use the cheaper of $C_s/P_s$ and $C_*$ in \eqref{eq:switch} and execute the corresponding offer. The same proof covers this variant.

\pp{Termination.}
A live traversal buys at least one new test. Every other event either buys a new test or crosses a strictly higher price. Once all prices are available the rates have positive sum by Lemma~\ref{l:charge} unless the verdict is determined. At most $n-1$ price crossings and $n$ purchases give at most $2n-1$ events. The only stopping rule is logical certification.

\nextpage
\section{Proof of Theorem~\ref{t:main}}

Write $\tau$ for the final price threshold. At any live sign the restricted leaf count $m$ is at most $n$, and $W\le mt$. Lemma~\ref{l:joint} gives
\[
    S_s\left(\frac{C_s}{P_s t}\right)^\beta\le n,\qquad
    \min\left(S_s,\frac{C_s}{P_s t}\right)\le n^r .
\]

Indeed, the smaller quantity $u$ has $u^{1+\beta}\le n$.

\pp{Bill for all completion attempts.}
If a traversal is selected, its conditional mean price is at most $n^r t$ times its conditional probability of ending the evaluation. Indeed that probability is at least $P_s$ for the restricted offer and one for the full offer. Apply the minimum bound and the switch rule. Multiply by the probability of reaching each attempt and sum. The events that particular attempts end the evaluation are disjoint and $t=\tau$ on each. The mean bill, including unsuccessful attempts, is at most $n^r\E\tau$.

\pp{Bill for individually funded tests.}
At the left endpoint of every interval both rate sums are at most $n^r$. At least one sign has $P_s\le1/2$, so its rate sum is at most $n^\alpha/2$ by Lemma~\ref{l:amplify}. These rates are fixed throughout the interval. Every individual purchase is fully funded, so on each path their total price is at most
$(n^r+n^\alpha/2)(\tau-\min_i c_i)$. We count even the credit left unused when a traversal purchases a test.

\pp{Bounding the time.}
Fix a comparator on the same complete input. Write $J$ for its original request set. At the start of an interval, conditional on the current history $h$, simulate it from the beginning, supplying known answers and aborting before the first request whose original price exceeds $t$. Count success for sign $s$ exactly when the simulation ends normally with that verdict.

A successful comparator certificate uses only available tests and survives the adverse substitution. Unknown inputs irrelevant to a sign may be supplied as independent private coins. The still unseen inputs have their product law conditional on $h$. The probability of asking a fresh coordinate is at most its conditional probability of belonging to $J$. Add the two applications of Lemma~\ref{l:charge} to get
\[
             \Pr(M\le t\mid h)
                 \le \E\left[\sum_{i\in J} b_i\ \middle|\ h\right].
\]
Multiply by the interval length, known at $h$, and sum in expectation. No test price lies strictly inside an interval. Since the function is nonconstant, $J$ is nonempty and $M$ is a test price at least as large as the initial threshold, the left side integrates to $\E(\tau-M)_+$. On each path the \emph{same} set $J$ occurs at all intervals, and each coordinate receives at most its price over the entire run. Thus
\[
      \E(\tau-M)_+\le \E\sum_{i\in J} c_i\le\E T .
\]
The consequence $\E\tau\le\E M+\E T$ and the two bills prove the theorem. \hfill$\square$

\nextpage
\section{Implementation and a lower bound for a given tree}

\pp{Computing the offers.}
Count only the reached branch of the evaluator. At each live gate compute its ordinary rate sum and its chosen sum separately. A leaf has ordinary rate $p_i$. At an OR the two ordinary vectors concatenate. At an AND with child probabilities $x,y$ the ordinary vectors are multiplied respectively by
\[
               \frac{y(1-x)}{1-xy},\qquad
               \frac{x(1-y)}{1-xy}.
\]
These identities follow by differentiating the gate probability. Keep a pointer to the least-sum candidate. A downward pass with the indicated multipliers or the selected lift recovers all rates. The prices $C_s$ use the two possible orders at every gate. Both passes take linear arithmetic work per event.

\pp{Bit complexity.}
Any subtree probability has denominator dividing the product of prior denominators. Any depth-first mean price has denominator dividing that product times the product of price denominators. An ordinary shift is a prior minus a conditional mean on failure. Each selected nonzero shift is an ordinary one from some subtree. Hence these data and the sums and comparisons used in the offers have polynomial bit length independently of the balances.

Keep a common denominator $D$ for prices, balances and $t$. At an interval let $E$ be a common denominator for its rates $a_i/E$ with nonnegative integer numerators, all of polynomial bit length. For a purchase of $j$, the duration has denominator dividing $Da_j$. For a price crossing alone it divides $D$. The updated data therefore have a common denominator dividing $DEa_j$ in the former case and $DE$ in the latter. Each step adds polynomially many bits. Balances never exceed prices. A purchase interval lasts at most $c_j E$ and a crossing interval at most the maximum price. Their sum $t-\min_i c_i$ also has polynomial bit length. All decisions use rational arithmetic. The exponents occur only in the analysis.

\pp{A separate lower estimate.}
For a given tree, make every price available at time zero, permit no completion offers and take the ordinary indicator on both signs. Its combined rate at a residual with true probability $P$ is
\[
                     d_i=\frac{p_i(1-p_i)\partial_i P}{P(1-P)} .
\]
Start with zero balances. The same integrated comparison now gives $\E\tau\le\opt$, since the comparator can always finish and the left side at every interval is one. Revealing extra answers early at no charge in this lower-bound computation preserves the inequality. The estimate need not be tight. It is an expectation over executions. Computing that expectation by direct enumeration may require exponential time.

\nextpage
\section{When the lower estimate is exact}

\begin{proposition}
Suppose the root is an OR of disjoint live subtrees of arbitrary depth. In subtree $j$ suppose $c_i=a_j d_{ji}$ for $a_j>0$, where $d_{ji}$ is its own initial combined rate as defined above. There is an optimal policy that tries the subtrees in increasing order of $a_j/y_j$, where $y_j$ is their probability of success. Each may use any depth-first order. At an AND root replace $y_j$ by its probability of failure.
\end{proposition}

\begin{proof}
Each live leaf is pivotal on some assignment and hence has positive rate. At prices given by a subtree's own combined rates, every depth-first traversal has mean one. The leaf case is immediate. At an OR the two child vectors are multiplied by $x/P,y/P$, giving mean $[x+(1-x)y]/P=1$ for the first order and the same for the other. Use failure probabilities at an AND.

At the OR root, all tests in untouched subtree $j$ acquire the same fraction $y_j/(Pa_j)$ of their price per unit time. On funding them all, reveal that entire subtree for free in the lower calculation. An actual depth-first traversal there has mean $a_j$. Sort by $v_j=a_j/y_j$, put $v_0=0$, and write $Q_j=\prod_{i<j}(1-y_i)$ and $Q=\prod_i(1-y_i)$. The time increment upon reaching position $j$ is $(v_j-v_{j-1})(1-Q/Q_j)$. Consequently
\[
 \E\tau=\sum_j(v_j-v_{j-1})(Q_j-Q)=\sum_j a_j Q_j,
\]
exactly the price of the stated policy. The dual statement follows by complementation.

There is also a direct lower bound. In any exact comparison tree let $H_j$ be the event that its transcript certifies child $j$ positive. Apply Lemma~\ref{l:charge} to that child with the other inputs supplied as independent coins. The ordinary rates are $y_j d_{ji}$, so the comparator's mean payment in the child is at least $v_j\Pr(H_j)$. Every true transcript forces at least one child true, since false completions in disjoint children can be combined. Summing gives the lower bound $\E[\min_{j:\,F_j=1} v_j]$, taking the empty minimum to be zero. This is again $\sum_j a_j Q_j$.
\end{proof}

\pp{Scope.}
For general prices the same formula with $a_j=\min_i c_i/d_{ji}$ gives a lower bound by price reduction. This is an instance test. The general guarantee in Theorem~\ref{t:main} does not rely on the proportionality condition. In particular a policy need not finish an open subtree before visiting another.

\pp{Example of saved credit.}
Consider $(a\land b)\lor(c\land d)$ at prices $(1,4,1,8)$ and probabilities $(1/2,3/4,2/3,1/3)$. At the first threshold only a negative certificate is possible. Its rates on $a,c$ are $1/10,2/15$. On reaching price four their balances are $3/10,2/5$. Both signs now contribute. The new rate on $a$ is $36/95$, so it reaches one at time $421/72$. If it fails, $b$ is unnecessary. The balance on $c$ is already $391/540$. The next purchase is $c$ at time $267/40$. A failure ends the investigation for two units. A success makes $d$ necessary, and the total bill is ten. The time variable need never be paid.

\nextpage
\section{Relation to prior work and scope of verification}

\pp{Choice of grouping.}
After each restriction and simplification, one may flatten adjacent gates of the same kind. Compute traversals from the leaves up, sorting children by increasing $C/P$ at an OR and $C/(1-P)$ at an AND, breaking ties by label. Adjacent exchange gives the minimum depth-first cost for that gate \cite[Observation~10]{greiner}. A right-associated chain realizes this order. Use the resulting binary grouping for both the rates and the traversal at this event. Hold it fixed until the next event. The estimates in Sections~2--4 apply to each grouping, and Section~6 carries only the balances and the common comparator across events. Thus this variant has the same guarantee, with $O(n\log n)$ additional rational comparisons per event. The rates can change, so the realized cost need not decrease.

\pp{Comparison classes.}

The exponent in the static rate bound is inherited from the amplification theorem of Dubiner and Zwick \cite{dz}. For the corresponding uniform-input average sensitivity bound see Impagliazzo and Kabanets \cite[Theorem~7.3]{ik}. The use of amplification here is to couple a normalized charge to a price per successful evaluation over the entire probability range. Greedy use of cost-weighted influence also appears in Blanc, Lange and Tan \cite{blt} for an error-tolerant problem. Our termination rule requires a certificate even for a verdict whose prior probability is extremely small.

Approximation to an optimal fixed order, as studied by Happach et al.\ \cite{hhl}, uses a different comparison class. The adaptivity gap in \cite{hklw} matters for this distinction. The partition-matroid guarantees of \cite{hps} treat an important class of unit-price tests. Theorem~\ref{t:main} compares with the unrestricted adaptive optimum for an arbitrary-depth read-once tree and arbitrary prices. It gives no guarantee for variables that occur repeatedly, correlated tests, elapsed time or fees for retaining unfinished work.

\pp{Verification.}
The Lean theorem \texttt{PriceClock.price\_clock} gives existence and correctness of the evaluator on the fixed binary tree, a pathwise query bound and the expected price guarantee against adaptive comparison trees. The formal development includes the analytic estimates, the two-sign rule, the comparison on residual formulas and bounds on the numerators and denominators of the clock states. Section~8 also has a formal proof using the direct witness bound. The running-time analysis, the general lower-estimate process and the regrouping argument above are written proofs. The reference implementation uses exact rational arithmetic and includes the optional full traversal. It is tested separately.

\pp{Why the same rates recur.}
In Section~7 the number $d_i$ is the difference between the conditional means of test $i$ under the two verdicts. It also measures how much a single observation can change a decision outside the subtree. The appendix uses this second interpretation to characterize when one can commit to finishing a subtree before returning to the larger problem. Theorem~\ref{at:contract} gives the converse to the proportional-price rule for lossless replacement.

\nextpage
\appendix
\renewcommand{\thesection}{A.\arabic{section}}
\renewcommand{\theHsection}{app.\arabic{section}}
\head{Appendix A\\The cost of hiding partial results}
Consider an investigation whose only relevant outcome is one bit. We compare observing its components separately with buying its final answer for a fixed price. The largest possible increase in optimal expected cost, over all independent surrounding Boolean tasks, equals the value of a binary discrimination problem with optional stopping. Two outside tests suffice to approach the supremum. For a monotone investigation the exact threshold price is the least ratio of component price to the separation it gives between the two conditional laws. This gives a polynomial test for lossless replacement of a read-once subtree and a bound on the price of coarsening several subtrees simultaneously.

\section{A replacement question}

A block contains independent tests $X_i$ with $\Pr(X_i=1)=p_i\in(0,1)$ and prices $c_i>0$. Write $F=F(X)$ for its nonconstant Boolean output, $P=\Pr(F=1)$ and $Q=1-P$. A context has its own independent tests, independent also of $X$, and asks for the exact value of $g(F,Y)$, where $Y$ denotes all outside replies. The goal depends on the block only through its output. All observations can be interleaved. The verdict must hold on every completion of the purchased answers.

In the expanded problem the decision maker may inspect each component. In the compressed problem the only available observation inside the block is $F$ itself, at a quoted price $a>0$. Denote the respective optimal expected costs by $C_g$ and $C_g(a)$. Each optimum exists by finite backward induction. Repeated purchases can be suppressed and independent randomness cannot improve the optimum.

The outside task may favor different actions depending on which block outcome is more likely. A partial investigation may influence the order of the outside tests without determining $F$. How much can that matter?

\pp{Main quantity.}
We measure the largest additive loss
\[
              L(a)=\sup_g \big[C_g(a)-C_g\big],
\]
including all choices of independent outside probabilities and prices. We will get the same answer using only contexts of the form $(F\land Y)\lor Z$ with two outside bits.

\nextpage
\section{An exact expression}

A reader $\pi$ may inspect components, branching on their replies, and stop at any time. It need not determine $F$. Write $T$ for its transcript and $k_\pi$ for its expected bill under the original law. Random seeds may be included in $T$. Write
\[
 s_\pi=\mathrm{TV}\big(\mathcal L(T\mid F=1),\mathcal L(T\mid F=0)\big).
\]
We use total variation in $[0,1]$, the maximum difference between the two probabilities of the same event. A reader that purchases nothing has $k_\pi=s_\pi=0$.

\begin{theorem}\label{at:loss}
For every nonconstant block and price $a>0$,
\[
          L(a)=\max_{\pi}\{a\,s_\pi-k_\pi\}.
\]
The supremum is unchanged when restricted to $(F\land Y)\lor Z$ as above. In particular the largest universally safe quote, meaning $C_g(a)\le C_g$ in every context, is
\[
            \Gamma=\min_{\pi:\ s_\pi>0} k_\pi/s_\pi .
\]
\end{theorem}

The reader's optimum is a maximum over finitely many deterministic trees. Conditioning on its coins cannot decrease the available information, and the objective with coins included averages the deterministic objectives. Positivity of prices and nonconstancy give $0<\Gamma\le D$, where $D$ is the standalone optimal cost of determining $F$.

\pp{A discrimination interpretation.}
At a transcript of posterior $p=\Pr(F=1\mid T)$, Bayes' rule gives the conditional likelihood difference $(p-P)/(PQ)$ relative to the prior transcript probability. Hence
\[
              s_\pi=\E\frac{(p-P)_+}{PQ}.
\]
The maximum is computable by allowing the reader to stop at each partial assignment for reward $a(p-P)_+/(PQ)$ or buy any further test and continue. The computation has at most $3^n$ states for $n$ bits. The terminal reward is an accounting device. An outside task still needs a logically certain verdict.

\pp{Two different prices.}
A quote $D$ can always be implemented by determining the block on demand. It gives $C_g\le C_g(D)$, because entry into a previously untouched block is independent of its contents. Requiring equality for every context forces $a=D$ by using the block alone. Thus lossless replacement is equivalent to $D=\Gamma$.

\nextpage
\section{Charging the value of partial observations}

Fix a deterministic expanded policy. At an outside history $y$, let $V$ be the optimal further cost if the block is untouched and available for price $a$. Let $V_0,V_1$ be the costs if its respective value is supplied for free. They refer only to $y$. Then
\[
                    0\le R=V-QV_0-PV_1\le a.
\]
One can always buy the answer immediately, and a free answer can be ignored.

For each policy prefix, take the observed internal assignment. Let $u$ and $w$ be its probabilities conditional on $F=0$ and $F=1$, respectively. Set $m=\min(u,w)$ and $b=Qu+Pw$. These are cylinder probabilities for the internal variables alone. The probability of reaching this prefix is $b$ times the probability of its outside cylinder. Use the potential
\[
       W=Qu V_0+Pw V_1 + mR
        =mV+Q(u-m)V_0+P(w-m)V_1.
\]
The three coefficients in the second expression are nonnegative and sum to $b$.

\pp{Outside purchase.}
If the policy buys an outside observation priced at $c$, the three optimal costs satisfy their individual Bellman inequalities for this action, allowing a redundant purchase if necessary. The weights do not change. Thus $W\le bc+\E_y W_{\rm child}$, where the expectation uses only that outside reply.

\pp{Inside purchase.}
The outside state stays fixed. The child masses $u_i,w_i$ sum to $u,w$ respectively. Now
\[
         W-\sum_i W_i=(m-\sum_i m_i)R\le a(m-\sum_i m_i),
\]
since $\sum_i\min(u_i,w_i)\le\min(u,w)$. At a terminal node $W=0$. Indeed the answer is forced for every block value of positive remaining mass. If both are possible the outside information already suffices for the atomic task too.

Multiply the inequalities by the outside cylinder probabilities and sum, starting with potential $C_g(a)$. For a fixed full outside assignment, following the policy with those answers supplied defines a reader $\pi_y$. Its common mass losses telescope to one minus the terminal overlap, exactly $s_{\pi_y}$. Integrating over outside assignments gives
\[
 C_g(a)\le\E[\text{outside bill}]+a\,\E_y s_{\pi_y}.
\]
Its inside bill has mean $\E_y k_{\pi_y}$. Applying the estimate to an optimal expanded policy proves the upper bound in Theorem~\ref{at:loss}.

\nextpage
\section{Approaching the supremum with two outside tests}\label{at:two}

Fix any internal reader $\pi$. Choose an event $A$ on its transcript with
\[
          \Pr(A\mid F=1)-\Pr(A\mid F=0)=s_\pi.
\]
Take independent outside tests $Y,Z$ with probabilities $u,v\in(0,1)$ respectively. The target is $(F\land Y)\lor Z$. Set
\[
             c_Y=a/Q,\qquad c_Z=(a/P+vc_Y)/u .
\]
These are finite positive prices, rational for rational data. Compare to a decision maker who receives $F$ for free, and call that mean cost $B$.

When $F=0$ the informed decision maker needs only $Z$. When $F=1$ it is optimal to try $Y$ before $Z$. Indeed reversing the order then costs an extra
\[
           u c_Z-v c_Y=a/P.
\]

\pp{Compressed policy.}
Buying $F$ first achieves $B+a$. Opening with $Y$ wastes at least $c_Y$ when $F=0$, giving mean excess at least $Q c_Y=a$. Opening with $Z$ loses at least $a/P$ when $F=1$, also giving mean excess at least $a$. These lower bounds allow the block answer free after the first action. Hence the compressed optimum is exactly $B+a$.

\pp{Expanded policy.}
Run $\pi$ first. On $A$ buy $Y$. If it is zero, buy $Z$ and finish. If it is one, determine $F$ and buy $Z$ only if needed. Off $A$ buy $Z$. If it is one, finish. If it is zero, determine $F$ and buy $Y$ only if needed. Cached answers can always be reused.

The additional bill for completing the block is at most $(u+1-v)\sum_i c_i$ in expectation. The mean excess outside price above $B$ is exactly
\[
       Qc_Y\Pr(A\mid F=0)+P(a/P)\Pr(A^c\mid F=1)=a(1-s_\pi).
\]
Thus
\[
       C_g(a)-C_g\ge a s_\pi-k_\pi-(u+1-v)\sum_i c_i .
\]
Letting $u\downarrow0$ and $v\uparrow1$ finishes the proof. With $u=1-v=\delta$, the deficit is at most $2\delta\sum_i c_i$, while $c_Z$ grows like $a/(PQ\delta)$. The informed bill $B$ also diverges in this construction. The result concerns an additive amount. \hfill$\square$

\nextpage
\section{The threshold for a monotone block}

Suppose $F$ is increasing. Write $\partial_iP$ for the difference between success probabilities after setting $X_i$ to one and zero. The single-test separation is
\[
       d_i=\Pr(X_i=1\mid F=1)-\Pr(X_i=1\mid F=0)
          =\frac{p_i(1-p_i)\partial_iP}{PQ}.
\]
It is strictly positive exactly on essential coordinates.

\begin{theorem}\label{at:simple}
For every such block,
\[
              \Gamma=\min_{i:\,d_i>0} c_i/d_i .
\]
For every $a>0$ the following bounds hold.
\[
 \max_i(a d_i-c_i)_+
 \ \le\ L(a)\ \le\
 \min\left\{(a-\Gamma)_+,\ \sum_i(a d_i-c_i)_+\right\}.
\]
\end{theorem}

\begin{proof}
Let $v_i$ be the prior probability that $\pi$ reads $i$. For the transcript event $A$ used above, a directional form of the resampling inequality of O'Donnell et al.\ \cite{osss} gives
\[
   PQs_\pi=\Cov(\id_A,F)
       \le \sum_i v_i p_i(1-p_i)\partial_iP .
\]
Indeed, run $\pi$ on $X$, replacing queried positions by independent fresh draws in a separate vector $X'$. At the end $X'$ has the product law independently of the transcript. Telescope $\id_A(F(X)-F(X'))$ over the replacements and keep the positive parts of the successive drops of $F$. Given the prefix just before a query, the other entries in the hybrid vector have their independent priors. A drop requires a pivotal setting and a change from one to zero, giving the indicated coefficient.

Thus $s_\pi\le\sum_i v_i d_i$ and $k_\pi=\sum_i v_i c_i$. Each single test alone has separation exactly $d_i$. This gives the equality for $\Gamma$ and the lower estimate. The upper estimates follow from $s_\pi\le1$, $k_\pi\ge\Gamma s_\pi$ and $0\le v_i\le1$.
\end{proof}

\pp{A necessary observation.}
An exact reader observes $i$ on every setting of the other bits on which $i$ is pivotal. Otherwise those two completions are indistinguishable. Since $s_\pi=1$ for an exact reader, we also have
\[
            D\ge\Gamma+\sum_i(c_i-\Gamma d_i)\partial_iP .
\]

\nextpage
\section{Exactly when a subtree can be hidden}

\begin{theorem}\label{at:contract}
Let $F$ be a read-once AND/OR tree with no constants and independent full-support inputs. Replacement by one test at its standalone optimal expected price preserves the optimal expected cost in every read-once context if and only if all $c_i/d_i$ agree. The condition and the common price can be computed in polynomial time on binary rational input.
\end{theorem}

\begin{proof}
Every leaf is essential. If the ratios differ, the last lower bound gives $D>\Gamma$. The construction in Section~\ref{at:two} with $a=D$ and a single minimizing probe gives a strictly cheaper expanded policy for some two-leaf context. This context preserves the read-once property.

For sufficiency we check that at prices $d_i$ every recursive depth-first order costs one in expectation. This holds at a single leaf. At an OR of two children of probabilities $x,y$, the respective local price vectors are scaled by $x/P$ and $y/P$. This follows from the formula for $d_i$ and $1-P=(1-x)(1-y)$. Trying the first child first costs $[x+(1-x)y]/P=1$ by induction. The other order gives the same value. At an AND apply the argument to the complementary outcomes. Therefore at prices $\Gamma d_i$ the standalone optimum is $\Gamma$ and Theorem~\ref{at:loss} applies in every independent context, even one that is not read-once.

One upward pass computes the probabilities and a downward pass computes the derivatives using the gate rules. All subtree probabilities and outside pivotal probabilities are sums of product masses with each coordinate used at most once, so common denominators can be chosen as products of the input denominators. Ratios have polynomial bit length.
\end{proof}

\pp{Example.}
Return to the two bundled checks in Section~1. Either check can approve the job. Each passes independently half the time. The checks cost \$3 and \$9. As one line of a plan the job has probability $3/4$ and expected price \$7.50. Both separations are $2/3$, so its safe quote is only \$4.50.

Now a third independent check can approve the same job, with probability $1/2$ at price \$5. With the two original checks hidden together, either order has expected price \$8.75. With access to the components, buy the \$3 check, then the \$5 check if needed, and leave the \$9 check last. Stop at the first approval. The expected price is \$7.75. Ordering by increasing price is optimal here by adjacent exchange.

For the original block alone $L(7.5)=2$. The lower bound of Theorem~\ref{at:simple} uses the \$3 test and matches its sum upper bound. Thus the third check realizes half the maximum possible loss. No outside decision problem in the model loses more than \$2 in expectation at this quote. Section~\ref{at:two} approaches the limit with a very large outside bill.

\nextpage
\section{Choosing how much detail to expose}

Cut a read-once tree into disjoint rooted subtrees covering all leaves. Write $\mathcal B$ for this collection of blocks. For each block $j$ choose a concrete exact internal procedure of mean price $a_j$, for example its least-cost recursive depth-first traversal. That choice may cost more than the standalone optimum. Plan in the compressed tree with those prices. On request carry out the indicated internal procedure before continuing. No other procedure has used any information in that block, so the expected bill is exactly the compressed policy's expected bill.

\begin{proposition}
Let $C$ be the fully expanded optimum and $U$ the compressed optimum at the chosen prices. For each block write $d_{ji}$ for its own separations. Put
\[
  \ell_j=\min\left\{a_j-\Gamma_j,\ \sum_{i\in j}(a_j d_{ji}-c_i)_+\right\},
  \qquad \lambda_j=a_j/\Gamma_j .
\]
Then
\[
  C\le U\le \min\left\{C+\sum_{j\in\mathcal B} \ell_j,\ 
                          C\max_{j\in\mathcal B}\lambda_j\right\}.
\]
One may replace each $\ell_j$ by its exact single-block loss $L_j(a_j)$.
\end{proposition}

\begin{proof}
Compress one block at a time. The rest of the problem, including already replaced blocks, is an independent outside task. The additive bounds telescope. For the ratio first compress all blocks at their safe prices, which only lowers the optimum. Apply the same optimal policy with the actual prices. Every path costs at most the displayed factor times its previous bill. Optimal replanning can only reduce the mean.
\end{proof}

\pp{A budget of $k$ visible blocks.}
Compute $\ell_v,\lambda_v$ for each rooted subtree. The minimum certified additive allowance for a partition with $j$ blocks under node $v$ is given by
\[
       B_v(1)=\ell_v,\qquad
       B_v(j)=\min_{1\le h<j}\{B_l(h)+B_r(j-h)\},\qquad j>1,
\]
using children $l,r$ and infinite value for infeasible counts. Replacing addition by maximum and $\ell$ by $\lambda$ minimizes the certified ratio. Each calculation uses $O(nk^2)$ arithmetic after the node estimates are prepared. It minimizes an upper bound. The individual worst contexts need not coincide.

For $k=O(\log n)$, the compressed decision problem is solvable by backward induction in polynomial time. For a computed compressed optimum $U$, the bounds give lower certificates $U-\sum_j\ell_j$ and $U/\max_j\lambda_j$ for $C$. The cost of computation is separate from the test prices. Neither bound is uniformly small on arbitrary trees.

\nextpage
\section{What equality costs at each observation}

The proof of the monotone threshold gives a local way to recognize equality, including for some functions with repeated variables. Fix an exact deterministic tree with no repeated query on a path. At a node querying $i$ let $h$ be the preceding assignment and $w_h$ the probability of reaching the node. Write $z$ for the still fresh entries other than $i$, and $h'$ for independent fresh draws of the coordinates in $h$. Define
\[
    J(h,z)=F(h,1,z)-F(h,0,z)\in\{0,1\}.
\]
This is the indicator that $i$ is pivotal. A query is \emph{compatible} at this node if $J(h',z)=1$ implies $J(h,z)=1$ for all $h',z$.

\begin{proposition}
For this tree, with $v_i$ its probabilities of reading the leaves,
\[
   \sum_i v_i d_i-1 =
   \frac1{PQ}\sum_{h\ {\rm querying}\ i}
      w_h p_i(1-p_i)\E_{h',z}\!\left[J(h',z)(1-J(h,z))\right],
\]
where the sum on the right includes every internal node with its own label $i$. Equality in the price bound $\sum_i v_i d_i\ge1$ holds exactly when every query is compatible. This condition is independent of the interior probabilities.
\end{proposition}

\begin{proof}
Repeat the resampling proof with $\id_A=F(X)$. At the current step the real and resampled bits $X_i,Y_i$ are fresh. The drop in the hybrid value is $J(h',z)(X_i-Y_i)$. Multiplying by $F(h,X_i,z)$ and averaging those two bits gives $p_i(1-p_i)J(h',z)J(h,z)$. The sum of these contributions is $PQ$, while dropping $J(h,z)$ from the sum gives $PQ\sum_i v_i d_i$. Every gap term is nonnegative, and every assignment has positive mass.
\end{proof}

Consequently, after ignoring inessential coordinates, a monotone block can be replaced losslessly in all contexts exactly when prices are proportional to the separations and there exists an exact tree using only compatible queries. The second condition can be checked by recursion on partial assignments, trying all compatible next tests and requiring both descendants to succeed. This can be exponential in the number of inputs.

The equality phenomenon is related to the sufficient separated-tree condition of O'Donnell et al.\ \cite[Sec.~3.5]{osss}. The next example distinguishes the two conditions on a given tree.

\nextpage
\section{Two examples and a finite audit}

\pp{A tight tree outside the separation criterion.}
Consider $F=bc\lor ad\lor cd$ with juxtaposition denoting AND. Test $a$. On zero evaluate $c\land(b\lor d)$ in the indicated order. On one evaluate $d\lor(b\land c)$ in the indicated order. This tree is tight for all interior probabilities. For the second test, $c$ can be pivotal with $a=1$ only when $b=1,d=0$, where it is also pivotal with $a=0$. The check for $d$ on the other side is dual. For the third test $b$ can be pivotal only for $c=1,d=0$ and then $a$ is immaterial. Each last test is pivotal at its actual prefix.

This particular tree is not separated. On $(a,b,c,d)=(1,1,0,0)$ the whole tree returns zero and its subtree computing $b\lor d$ returns one, yet both read $b$. Testing $c$ first, then computing $ad$ on zero and $b\lor d$ on one, gives a separated tree. The function has no read-once monotone formula. The two ones on $c,d$ are a minimal positive certificate and the two zeros there are a minimal negative certificate. In a read-once tree a minimal positive and a minimal negative certificate share exactly one variable, by induction over the gates.

\pp{How many lines to keep.}
Let all six replies in the next expression be independent and fair. Take prices $(3,9,2,2,2,2)$ in order.
\[
               (x_1\lor x_2)\ \lor\
                  \big((x_3\lor x_4)\land(x_5\lor x_6)\big).
\]
Keep the supplied grouping. The right block can be contracted exactly. The left block is the earlier example. Retaining the two blocks gives expected price $273/32$. Exposing $x_1,x_2$ separately allows the order $x_1$, right block, $x_2$. This costs $243/32$, and the zero allowance for the resulting three entries certifies optimality even against unrestricted interleaving. The dollar amounts are illustrative.

\pp{Computational scope.}
The independent integer calculation in the supplement compares the exact discrimination value and the two-test construction on all 254 nonconstant three-bit truth tables, with specified prices, probabilities and three quotes each. A separate check on all 7,581 increasing five-bit functions finds 1,497 nonconstant functions admitting a compatible tree. The 837 nonconstant read-once functions among them allow every sequence of compatible essential queries to continue to a verdict in that finite check. Existence alone is enough for the equality assertion. These counts are diagnostics, with no large-instance efficiency conclusion.

\nextpage
\section{Relation to earlier results and limitations}

Greiner, Hayward, Jankowska and Molloy \cite[Theorem~20 and Observation~23]{greiner} prove the sibling ordering theorem and the replacement of a class of equal-ratio sibling tests by a single test. The sufficient direction of Theorem~\ref{at:contract} for read-once contexts can be recovered by applying that operation from the leaves upwards. Indeed proportionality of prices to the local separation vector is inherited inside each child. After those children are contracted, their effective prices are proportional to their probabilities of resolving the parent. The same authors give examples where the best first move inside a subtree depends on the exterior \cite[Sec.~6]{greiner}.

Our question concerns the converse and the magnitude of the possible loss. The comparison permits stopping a partial investigation with no answer about the block. The outside decision must still be correct. The proof prices the amount by which partial observation can separate the two conditional transcript laws. The common mass argument is related to maximal agreement of prefixes \cite{voll}. The use of product resampling for the monotone threshold builds on the decision-tree influence inequality \cite{osss}.

\pp{Scope.}
Theorem~\ref{at:loss} needs independence between inside and outside. The internal law enters there only through its conditional distributions given $F$, so the same proof works for any finite full-support internal law. The simple formula in Theorem~\ref{at:simple} uses independence inside the block too. For instance, a parity of two fair bits has zero single-test separation but separation one after both are read. Monotonicity is essential to the proof of the single-test formula.

A block may never be worth inspecting in a particular exterior despite a large worst-case loss. The estimate does not charge for delay, changing resources or communicating partially finished work. Applying it to a real plan requires checking whether the independence, prices, available observations and two-outcome assumption are credible.

\pp{Formal scope.}
The Lean results in \texttt{AtomReplacement.lean} cover the loss bound under explicit Bellman hypotheses, the monotone threshold and the read-once specialization. The passage from outside decision problems to those hypotheses, the legality and completion costs of the two-test construction, and the applications in Sections~A.7--A.9 are justified here on paper.

\nextpage

\section*{Reproducibility and contributions}
The source, exact finite checks, Lean files and a replayable proof export are distributed at
\href{https://github.com/OneMoreCupOfCoffee/read-once-evaluation/releases/tag/v1}{\texttt{github.com/OneMoreCupOfCoffee/read-once-evaluation}, release v1}.
The verification guide identifies the statements checked, the library revisions and the procedure for independent replay.

Nicholas Beauchamp directed the investigation. OpenAI Codex developed the arguments, manuscript, programs and Lean formalizations. Anthropic Claude reviewed the arguments and independently implemented checks. This work is primarily AI-generated. No human mathematical verification or determination of priority is claimed.

\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}
\bibitem{blt} G. Blanc, J. Lange and L.-Y. Tan. \emph{Query strategies for priced information, revisited}. \arx{2010.11381}.
\bibitem{dz} M. Dubiner and U. Zwick. \emph{Amplification by read-once formulas}. SIAM Journal on Computing 26 (1997). \href{https://doi.org/10.1137/S009753979223633X}{doi:10.1137/S009753979223633X}.
\bibitem{greiner} R. Greiner, R. Hayward, M. Jankowska and M. Molloy. \href{https://www.cs.umd.edu/projects/reucaar/aotree.pdf}{Finding optimal satisficing strategies for and-or trees}. \emph{Artificial Intelligence} \textbf{170} (2006). Numbering follows the linked author manuscript.
\bibitem{hhl} F. Happach, L. Hellerstein and T. Lidbetter. \emph{A general framework for approximating min sum ordering problems}. \arx{2004.05954}.
\bibitem{hklw} L. Hellerstein, D. Kletenik, N. Liu and R. T. Witter. \href{https://doi.org/10.1007/978-3-031-18367-6_10}{Adaptivity gaps for the stochastic Boolean function evaluation problem}. WAOA 2022, 190--210. See also \arx{2208.03810}.
\bibitem{hps} L. Hellerstein, B. M. Plank and K. Schewior. \emph{Approximating matroid basis testing for partition matroids using budget-in-expectation}. \arx{2601.06723}.
\bibitem{ik} R. Impagliazzo and V. Kabanets. \href{https://eccc.weizmann.ac.il/report/2013/163/}{Fourier concentration from shrinkage}. ECCC TR13-163 (2013).
\bibitem{osss} R. O'Donnell, M. Saks, O. Schramm and R. A. Servedio. \emph{Every decision tree has an influential variable}. FOCS, 2005. \href{https://www.cs.columbia.edu/~rocco/Public/focs05osss.pdf}{Author manuscript}.
\bibitem{voll} F. V\"ollering. \emph{On maximal agreement couplings}. \arx{1608.01511}, 2016.
\end{thebibliography}
\end{document}